\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A lower bound for first fit applied to k copies of a list}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\FF}{\mathrm{FF}}
\newcommand{\file}[1]{\texttt{#1}}

\title[First fit applied to $k$ copies of a list]{A lower bound for first fit applied to $k$ copies of a list}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
In $k$-times bin packing every item of a list $D$ has to be packed into $k$ different bins. Baghel, Ravsky and
Segal-Halevi studied the algorithm that applies first fit to $k$ copies of $D$, one after the other. They gave the
upper bound $3/2+1/(5k)$ for its asymptotic approximation ratio and conjectured that its absolute approximation ratio
is $1.375$ for every $k>1$. Ken Wu refuted this conjecture for $k=2$ in December 2026 with a list of eight items, for
which the ratio is $1.4$. We prove lower bounds that hold for arbitrarily large optimum: $859/600\approx1.4317$ for
$k=2$, and $4/3+1/(9k)$ for every $k$. In particular, the ratio does not tend to $1$ when $k$ grows. For $k=2$ a
complete computer search shows that seven is the least number of items for which the ratio can be larger than $1.375$.
For $k\ge3$ it remains open whether it can be larger than $1.375$.
\end{abstract}

\maketitle

\section{Introduction}

Baghel, Ravsky and Segal-Halevi \cite{BRS} conjectured that a version of first fit, applied to $k>1$ copies of a list of
items, never needs more than $1.375$ times the least number of bins. This is false. Ken Wu \cite{Wu} published a
counterexample for $k=2$ on 10 December 2026, at \url{https://kenwu.is-a.dev/lab/first-fit-twice-ratio/}. So the
refutation is not new here. This note adds larger lower bounds with proofs, for $k=2$ and for every $k$, that also hold when
the least number of bins is large.

Let $D$ be a finite list of items. The size of an item is a positive number, at most the capacity $S$ of a bin, and
different items may have the same size. For an integer $k\ge1$ let $D_k$ be the list that consists of $k$ copies of $D$,
one after the other. In \emph{$k$-times bin packing} \cite{BRS} the items of $D_k$ are packed into bins such that the
sizes in every bin add up to at most $S$ and no bin contains two copies of the same item. The least possible number of
bins is $\OPT(D_k)$.

The problem comes from the distribution of electricity in places where the demand is larger than the supply. The items
are households, their sizes are the demands, and $S$ is the supply. A bin is a set of households that can be connected
at the same time. If all $b$ bins of a packing of $D_k$ get the same share of the time, then every household is connected
for the fraction $k/b$ of the time. For three households with demands $2$, $1$, $1$ and the supply $3$ the best fraction is
$1/2$ for $k=1$, but $2/3$ for $k=2$, since the three pairs of households can be connected in turn.

The algorithm $\FF_k$ \cite[Section 5.1]{BRS} is first fit for the list $D_k$. It goes through the whole list $D$, then
through the whole list again, and so on, $k$ times. Every item is put into the first bin that has enough room and no
copy of this item. If there is no such bin, a new bin is opened behind the others. We write $\FF_k(D_k)$ for the number
of bins. For example, for $D=(10,20,11)$ and $S=31$ the bins of $\FF_2$ are $\{10,20\}$, $\{11,10\}$ and $\{20,11\}$, and
two bins would not be enough.

For $k=1$ this is the usual first fit algorithm. It never uses more than $1.7\,\OPT(D)$ bins, and the constant $1.7$ is
best possible \cite{DS}. For all $k$ and $D$ the authors of \cite{BRS} give the bound
\begin{equation}\label{eq:upper}
  \FF_k(D_k)\le\Bigl(\frac32+\frac1{5k}\Bigr)\OPT(D_k)+3k .
\end{equation}
In the other direction they found a list with eleven items for which $\FF_2$ uses $11$ bins while $8$ are enough. Because
of this list and of simulations they conjectured that for $k>1$ the absolute approximation ratio, that is, the supremum
of $\FF_k(D_k)/\OPT(D_k)$ over all lists, is $11/8=1.375$. The conjecture is repeated in \cite[Section 5.1]{BRS26}.

The counterexample of Wu \cite{Wu} is the list $D=(1,3,5,6,4,7,10,9)$ with $S=18$, for which $\FF_2$ uses seven bins while
five are enough. The ratio is $7/5=1.4$. The same source has a family of lists with growing optimum for which $\FF_2$ has the
ratio $79/56\approx1.4107$, found by computation. It leaves the case $k\ge3$ open and reports that short searches found
ratios of at most $4/3$ for $k=3$ and $5/4$ for $k=4$. We prove the following.

\begin{theorem}\label{thm:main}
\textup{(a)} For every integer $n\ge1$ there is a list $D$ with $\OPT(D_2)=600n$ and $\FF_2(D_2)=859n$.

\textup{(b)} Let $N=3\cdot2^h$ with an integer $h\ge0$. There is a list $D$ such that for every $k\ge1$
\[
  \OPT(D_k)=(3N-4)k\qquad\text{and}\qquad\FF_k(D_k)=(4N-6)k+\frac N3 .
\]
\end{theorem}

Let $R_k$ be the asymptotic approximation ratio of $\FF_k$, that is, the limit for $m\to\infty$ of the supremum of
$\FF_k(D_k)/\OPT(D_k)$ over all lists $D$ with $\OPT(D_k)\ge m$. The absolute ratio is at least $R_k$. If we let $n$ and
$h$ tend to infinity in Theorem~\ref{thm:main}, we get
\begin{equation}\label{eq:lower}
  R_2\ge\frac{859}{600}\approx1.4317\qquad\text{and}\qquad R_k\ge\frac43+\frac1{9k}\quad\text{for every }k\ge1 .
\end{equation}
For $k=3$ and $k=4$ the second bound is $37/27\approx1.3704$ and $49/36\approx1.3611$. The upper bound from \eqref{eq:upper} is $8/5$ for
$k=2$ and tends to $3/2$. In the examples that \cite{BRS} works out for all $k$, the ratio tends to $1$ when $k$ grows. By \eqref{eq:lower} the
worst case does not behave like this.

\section{Two copies}\label{sec:two}

We prove part (a) of the theorem. Let $S=636$, and let $D$ consist of $180n$ items of size $49$, $120n$ of size $107$, $120n$ of
size $160$, $180n$ of size $268$, $180n$ of size $319$ and $120n$ of size $369$, in this order. We have $49+268+319=636$ and
$107+160+369=636$. So the items of $D$ fill $300n$ bins completely. If we use this packing twice, we get a packing of $D_2$ into
$600n$ full bins. Hence $\OPT(D_2)=600n$.

Table~\ref{tab:two} shows what $\FF_2$ does. The idea is this. In the second copy the small items block the bins that contain an
item $319$, and the items $268$ are a little too large for the bins that contain an item $369$. So they need new bins.

\begin{table}[ht]
\centering
\begin{tabular}{rrlcrr}
\toprule
size & items & go into & items per bin & bins & room left\\
\midrule
$49$ & $180n$ & new bins & $12$ & $15n$ & $48$\\
$107$ & $120n$ & new bins & $5$ & $24n$ & $101$\\
$160$ & $120n$ & new bins & $3$ & $40n$ & $156$\\
$268$ & $180n$ & new bins & $2$ & $90n$ & $100$\\
$319$ & $180n$ & new bins & $1$ & $180n$ & $317$\\
$369$ & $120n$ & new bins & $1$ & $120n$ & $267$\\
\midrule
$49$ & $48n$ & bins with five items $107$ & $2$ & $24n$ & $3$\\
$49$ & $120n$ & bins with three items $160$ & $3$ & $40n$ & $9$\\
$49$ & $12n$ & bins with two items $268$ & $2$ & $6n$ & $2$\\
$107$ & $120n$ & bins with one item $319$ & $2$ & $60n$ & $103$\\
$160$ & $120n$ & bins with one item $319$ & $1$ & $120n$ & $157$\\
$268$ & $180n$ & new bins & $2$ & $90n$ & $100$\\
$319$ & $180n$ & new bins & $1$ & $180n$ & $317$\\
$369$ & $120n$ & new bins & $1$ & $120n$ & $267$\\
\bottomrule
\end{tabular}
\medskip
\caption{The algorithm $\FF_2$ on the list of Section~\ref{sec:two}: first copy (above) and second copy (below).}
\label{tab:two}
\end{table}

\emph{The first copy.} The sizes increase along the list. The items of one size fill new bins as in the upper part of the table,
and the room that is left in these bins is smaller than their size, hence smaller than all sizes that follow. So no item goes
into a bin with items of another size. Altogether $469n$ bins are opened.

\emph{The second copy.} The bins with twelve items $49$ have room $48$ and stay as they are. The items $49$ of the second copy go
first into the bins with items $107$, then into those with items $160$, and the last $12n$ of them into bins with items $268$. The
numbers per bin are right because $2\cdot49\le100<101<3\cdot49\le156<4\cdot49$. After this no bin with items of the sizes up to $268$
has more room than $100$. So the items $107$ go into the first $60n$ bins with an item $319$, two into each since
$2\cdot107\le317<3\cdot107$, and leave room $103$. The items $160$ go into the other $120n$ bins with an item $319$, one into each
since $2\cdot160>317$, and leave room $157$. Now the bins with an item $369$ have the most room, namely $267$, and the items $268$
do not fit. They open new bins, two in each. The items $319$ and $369$ need new bins as well, one for each item, because no bin
has more room than $317$. These are $90n+180n+120n=390n$ new bins.

In the second copy no item goes into a bin that contains items of its own size from the first copy. So the condition on two copies
of the same item never matters here. We get $\FF_2(D_2)=469n+390n=859n$, which proves part (a).

\section{Any number of copies}\label{sec:all}

We prove part (b). Let $N=3\cdot2^h$ and $S=4N$. We use the sizes
\[
  x_i=N+2^i,\qquad y_i=2N-2^i\quad(0\le i\le h),\qquad z=2N+1 .
\]
The smallest one is $x_0=N+1$. The list $D$ has four parts, in this order: (1) $N$ items $x_0$; (2) $N$ times the pair $y_0,x_0$;
(3) for $i=1,\dots,h$, one after the other, $N/2^{i-1}$ times the pair $y_i,x_i$; (4) $N$ items $z$. For $h=0$ this is
$D=(4,4,4,5,4,5,4,5,4,7,7,7)$ with $S=12$. The idea is that $\FF_k$ fills the bins only to about three quarters. The items $x_0$ in
part (1) close the bins that contain an item $z$ from the copy before, so that the items $y_i$ cannot use them.

\emph{The optimum.} The following bins are full:
\[
  y_0+z=4N,\qquad x_{i-1}+x_{i-1}+y_i=4N\quad(1\le i\le h),\qquad x_h+x_h+x_h=3N+3\cdot2^h=4N .
\]
The size $x_0$ occurs $2N$ times in $D$, and for $i\ge1$ the sizes $x_i$ and $y_i$ occur $N/2^{i-1}$ times. So $x_{i-1}$ occurs
twice as often as $y_i$, and $x_h$ occurs six times. Hence $D$ can be packed into $N$ bins of the first kind, $N/2^{i-1}$ bins of
the second kind for every $i$, which are $2N-6$ together, and two bins of the third kind. These are $3N-4$ full bins. So $k$ copies
of this packing are optimal, and $\OPT(D_k)=(3N-4)k$.

\emph{The algorithm.} We call a bin \emph{closed} if its room is less than $x_0$. No item goes into a closed bin. We show by
induction that after $j$ copies of $D$ there are $(4N-6)j+N/3$ bins, that $N$ of them contain one item $z$ and nothing else, and
that all others are closed.

Let $j=1$. Three items $x_0$ fit into a bin and four do not, because $3(N+1)\le4N<4(N+1)$. So part (1) fills $N/3$ bins with
three items each. They have room $N-3$ and are closed. Consider a pair $y_i,x_i$ in part (2) or (3), and suppose that all bins
are closed when it comes. Then $y_i$ opens a new bin, and $x_i$ goes into the same bin. Since $y_i+x_i=3N$, the room in this bin
is now $N$, so it is closed. Thus every pair adds one closed bin, and there are $N+(2N-6)=3N-6$ pairs. Finally, every item $z$
opens a new bin, since two of them do not fit together. Altogether we have $N/3+(3N-6)+N$ bins.

Now let the claim be true for some $j$. The $N$ items $x_0$ in part (1) of the next copy go into the $N$ bins with one item $z$,
one into each, because the room that is left there is $4N-(2N+1)-(N+1)=N-2$. After this all bins are closed. As before, the pairs
add $3N-6$ closed bins and the items $z$ open $N$ new bins. These are $4N-6$ more bins. No item meets its own copy: the items
$x_0$ of part (1) join an item $z$, and all other items go into bins that were opened during the same copy of $D$. This proves the
claim, and with it part (b).

\section{Short lists}\label{sec:short}

Figure~\ref{fig:seven} shows a list with seven items for which $\FF_2$ uses seven bins while five are enough. The second copies of
the items $4$, $5$ and $6$ would fit into the first bin, but it contains their first copies.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.95cm,y=0.105cm,font=\small]
  \foreach \bx/\lo/\hi/\sz/\col in {
    0/0/4/4/white, 0/4/9/5/white, 0/9/15/6/white,
    1/0/7/7/white, 1/7/15/8/white, 1/15/19/4/gray!35,
    2/0/12/12/white, 2/12/17/5/gray!35,
    3/0/10/10/white, 3/10/16/6/gray!35,
    4/0/7/7/gray!35, 4/7/15/8/gray!35,
    5/0/12/12/gray!35,
    6/0/10/10/gray!35,
    8/0/12/12/white, 8/12/17/5/white, 8/17/21/4/white,
    9/0/10/10/white, 9/10/17/7/white, 9/17/21/4/gray!35,
    10/0/8/8/white, 10/8/15/7/gray!35, 10/15/21/6/white,
    11/0/10/10/gray!35, 11/10/16/6/gray!35, 11/16/21/5/gray!35,
    12/0/12/12/gray!35, 12/12/20/8/gray!35}
  {
    \draw[fill=\col] (\bx,\lo) rectangle ({\bx+0.8},\hi);
    \node at ({\bx+0.4},{(\lo+\hi)/2}) {$\sz$};
  }
  \foreach \bx in {0,1,2,3,4,5,6,8,9,10,11,12}
    \draw[thick] (\bx,0) rectangle ({\bx+0.8},21);
  \node at (3.4,-2.9) {the seven bins of $\FF_2$};
  \node at (10.4,-2.9) {a packing with five bins};
\end{tikzpicture}
\caption{The list $D=(4,5,6,7,8,12,10)$ with $S=21$ and $k=2$. The bins of $\FF_2$ are shown in the order in which they are
opened. First copies are white, second copies are gray. Four bins are not enough, since the sizes in $D_2$ add up to $104$.}
\label{fig:seven}
\end{figure}

\begin{proposition}\label{prop:six}
If $D$ has at most six items, then $\FF_2(D_2)\le\frac43\,\OPT(D_2)$. So seven is the least number of items for which
$\FF_2(D_2)/\OPT(D_2)$ can be larger than $1.375$.
\end{proposition}

This is the result of a computation. The numbers $\FF_2(D_2)$ and $\OPT(D_2)$ depend only on the order of the items in $D$ and on
the family of all sets of items that fit into one bin. Number the items by size, from small to large. Then the family contains with
every set also the sets that arise if an item is left out, or replaced by an item with a smaller number. Moreover, if the sets
$A_1,A_2$ fit into a bin and the sets $B_1,B_2$ do not, it cannot happen that $A_1$ and $A_2$ together contain every item as often as
$B_1$ and $B_2$ together, because the total size is at most $2S$ for the first two and larger than $2S$ for the others. For six items there are $994$ families with
these properties that contain all sets with one item. For each of them and each of the $720$ orders a program computes both numbers,
and the largest ratio is $4/3$. Shorter lists are treated in the same way.

The ratio can also be larger than $1.375$ if $D$ itself can be packed into full bins, as in the simulations in \cite{BRS}. For $S=40$ and
$D=(17,5,9,20,12,10,19,20,21,21,23,23)$ we have $\OPT(D_2)=10$ and $\FF_2(D_2)=14$.

\section{Open questions and programs}

What is $R_2$? We only know that it lies between $859/600$ and $8/5$. Is $\FF_k(D_k)\le1.375\,\OPT(D_k)$ for every list and every
$k\ge3$? This part of the conjecture is open, and for $k=3$ the bound $37/27$ is only a little smaller than $1.375$. Does $R_k$ tend
to $4/3$ when $k$ tends to infinity?

Two Python programs without common code accompany this note. Both run the algorithm on the lists of Theorem~\ref{thm:main}, the program
\file{verify.py} item by item for $n\le2$ and for $h\le4$, $k\le5$, and \file{second\_check.py} with groups of equal bins for $n$ up to
$10^{12}$ and for $h\le24$, $k\le20$. Both make the search for Proposition~\ref{prop:six}, the first one with the sets that come from
integer sizes up to $9$, which gives the same $994$ families. The proof of Theorem~\ref{thm:main} does not use the programs.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}